\documentclass{article}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Hamiltonicity of random lifts has no zero-one law},pdfauthor={Ian D'Ambrosio}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\one}{\mathbf 1}
\newcommand{\good}{\mathcal G}
\title{Hamiltonicity of random lifts has no zero--one law}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
In 2005, Nathan Linial asked whether Hamiltonicity of random lifts obeys a zero--one law for every fixed base graph. We give a negative answer even for simple bipartite bases of arbitrarily high vertex connectivity. For an explicit 12-vertex multigraph, the Hamiltonicity probability converges to a limit between $161/480$ and $71/144$. A six-cycle with forced paths gives a coloring problem on the cycles of three independent random permutations. Frieze's three-permutation theorem supplies the completion step for the multigraph. A separate directed completion theorem gives simple bases with the same limit.
\end{abstract}

\section{The 12-vertex example}
Let $G$ be a fixed finite loopless multigraph with distinguished edges. Its random $n$-lift $L_n(G)$ replaces each vertex by $n$ points, called its fibre. Each edge gives a uniform perfect matching between the two fibres, independently of every other edge. All limits below take $n\to\infty$ with the base fixed. An event occurs with high probability if its probability tends to one.

Linial asked whether for every $G$ almost every or almost none of its lifts have a Hamiltonian circuit \cite[Problem~1, slide~28]{linial}. \L{}uczak, Witkowski and Witkowski restated the question in \cite[Problem~1]{lww}. Their positive theorem assumes minimum degree at least five and two edge-disjoint Hamilton cycles whose union is not bipartite. A separate preprint treats connected regular bases of degree at least three \cite{regular}. Neither formulation of Problem~1 explicitly addresses parallel edges. Theorem~\ref{simple} answers the question for simple graphs. We first give a shorter counterexample that allows parallel edges.

\begin{theorem}\label{main}
There is a constant $p$ with
\[
 \frac13 < \frac{161}{480}\le p\le \frac{71}{144}<\frac12
\]
such that $\Prb(L_n(G)\text{ is Hamiltonian})\to p$ for the fixed loopless multigraph $G$ in Figure~\ref{base}.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.16cm,y=.9cm,line cap=round]
 \coordinate (1) at (1.55,-.68); \coordinate (2) at (1.55,.68);
 \coordinate (3) at (0,1.30); \coordinate (4) at (-1.55,.68);
 \coordinate (5) at (-1.55,-.68); \coordinate (6) at (0,-1.30);
 \coordinate (a) at (5.15,1.30); \coordinate (b) at (5.15,-1.30);
 \draw[red!70!black,thick] (1)--(2) (3)--(4) (5)--(6);
 \draw[blue!70!black,thick] (2)--(3) (4)--(5) (6)--(1);
 \draw (1)--(2.27,0)--(2) (4)--(-2.27,0)--(5) (3)--(a) (6)--(b);
 \draw (a)--(b) (a) .. controls (4.25,.65) and (4.25,-.65) .. (b)
   (a) .. controls (6.05,.65) and (6.05,-.65) .. (b);
 \foreach \x/\y in {2.27/0,-2.27/0,2.83/1.30,2.83/-1.30}
   \draw[fill=white] (\x,\y) circle (2.5pt);
 \foreach \i/\side in {1/below,2/above,3/above,4/above,5/below,6/below}
   \fill (\i) circle (2pt) node[\side] {$\i$};
 \fill (a) circle (2pt) node[above] {$a_1$};
 \fill (b) circle (2pt) node[below] {$b_1$};
\end{tikzpicture}
\caption{The 12-vertex base. Each hollow point is a vertex of degree two. The three edges on the right are parallel.}\label{base}
\end{figure}

Start with the cycle $1,2,3,4,5,6,1$. Add paths of length two between $(1,2)$, $(4,5)$, $(3,a_1)$ and $(6,b_1)$, with distinct interior vertices. Join $a_1$ and $b_1$ by three edges.

Each lifted point over a vertex of degree two forces both incident edges into a Hamilton cycle. The forced paths leave two choices on each lifted component of the six-cycle. Section~\ref{reduction} finds the choices that do not trap a smaller cycle. Frieze's theorem completes the resulting paths with high probability. Sections~\ref{limit} and~\ref{bounds} prove convergence and bound the probability of finding such a choice. Section~\ref{connected} builds the simple examples, using the directed result proved in Section~\ref{completion}.

\section{Reduction to three permutations}\label{reduction}
Each added path lifts to $n$ disjoint paths that must occur in full in any Hamilton cycle. Suppress the internal vertices and retain the resulting uniform endpoint bijection. Call the paths between 1 and 2 and between 4 and 5 the bypasses.

Write $[n]=\{1,\ldots,n\}$. Relabel the six fibres along the path $1,2,3,4,5,6$ so that its five edge maps are identities. Let $\pi$ be the map from 6 to 1. Let $\sigma$ and $\tau$ be the bypass maps from 1 to 2 and from 4 to 5. Conditional on the five relabeling maps, $\pi,\sigma,\tau$ are independent uniform permutations.

Every point of the six fibres already has one forced edge. It needs one ordinary cycle edge. Each component of the lifted six-cycle corresponds to a cycle of $\pi$ and has exactly two perfect matchings. Color its labels red for the matching $12,34,56$, or blue for $23,45,61$. Write $R$ and $S$ for the red and blue sets. Define $\good_n$ as the event that a coloring satisfies both exclusions:
\begin{equation}\label{good}
 \text{No cycle of $\sigma$ lies in $R$, and no cycle of $\tau$ lies in $S$.}
\end{equation}
Here and below, fixed points count as cycles.

\begin{lemma}\label{paths}
A coloring satisfying \eqref{good} gives $n$ paths from the fibre of 3 to the fibre of 6. They cover the six fibres and the bypass interiors. A violated exclusion produces a proper closed component.
\end{lemma}
\begin{proof}
A cycle of $\sigma$ contained in $R$ closes up with the ordinary matching at $12$. A cycle of $\tau$ contained in $S$ closes up at $45$.
For the remaining components, cut each $\tau$-cycle at its red labels. Start at $3_i$ with $i$ red, go to $4_i$, and follow the bypass to $5_{\tau(i)}$. At a blue label return to 4 and repeat. At the first red label go to 6. These paths use each piece of the cut cycles once.

For blue $i$, start at $3_i$ and go to $2_i$. Follow the inverse bypass to 1 and return to 2 at red labels. At the first blue label $j$, go from 1 to $6_{\pi^{-1}(j)}$. This cuts the $\sigma^{-1}$-cycles at blue labels. The ends partition the fibre of 6 because $\pi$ preserves both colors. All selected edges and all bypass interiors belong to these paths or the closed components described above.
\end{proof}

For example, take $n=2$, $\pi$ the identity and $\sigma=\tau=(1\ 2)$. Color 1 red and 2 blue. After suppression, the paths are
\[
 (3_1,4_1,5_2,4_2,5_1,6_1),\qquad
 (3_2,2_2,1_1,2_1,1_2,6_2).
\]
If both bypass permutations are identities instead, each singleton contains a fixed point of each bypass. Neither color is available there.

\paragraph{Completion for the multigraph.}
Let $q_n=\Prb(\good_n)$. Lemma~\ref{paths} gives the upper bound $q_n$ on the Hamiltonicity probability. For the lower bound, expose the forced paths and the lifted six-cycle, but not the three parallel edge maps. On $\good_n$, choose the first valid coloring in a fixed order. Extend its paths through the forced connections to give $n$ disjoint paths from the fibre of $a_1$ to the fibre of $b_1$. They cover the lift.

Contract each path to one point. Regard the $a_1$ end as outgoing and the $b_1$ end as incoming. The three parallel edge maps now give three uniform permutations of the contracted points. Conditional on the chosen paths they remain independent because the endpoint relabeling composes each unexposed map with fixed bijections. A directed Hamilton cycle expands to an undirected Hamilton cycle by traversing each path from its $b_1$ end to its $a_1$ end.

Frieze's theorem says that the directed union of three independent uniform permutations of $[n]$ is Hamiltonian with high probability \cite[Theorem~2]{frieze}. It uses the union of their arc sets. Collapsing repeated arcs does not change existence, and for $n>1$ a loop cannot belong to a Hamilton cycle. Let $u_{1,n}$ be the success probability in that theorem. We have
\begin{equation}\label{sandwich}
 q_nu_{1,n}\le\Prb(L_n(G)\text{ is Hamiltonian})\le q_n.
\end{equation}
The lower bound uses just one valid coloring, not independence between different colorings.

\section{Convergence}\label{limit}
Write $(n)_k=n(n-1)\cdots(n-k+1)$, with $(n)_0=1$. Say a permutation hits a set if the set contains a whole cycle of the permutation.

\begin{lemma}\label{hits}
For disjoint nonempty sets of sizes $s_1,\ldots,s_k$ in $[n]$, a uniform permutation hits all the sets with probability $\prod_i s_i/(n)_k$.
\end{lemma}
\begin{proof}
Expand each hit event by inclusion--exclusion on contained cycles. A specified disjoint collection using $b$ labels occurs with probability $1/(n)_b$. On a given set of $a$ labels within one marked set, the signed sum of nonempty collections equals $\sum_{\rho\in S_a}(-1)^{1+\#\mathrm{cycles}(\rho)}$. It is 1 for $a=1$ and zero for $a\ge2$, by pairing permutations of opposite sign. Only one label per set survives.
\end{proof}

Order the cycles of $\pi$ by their least labels. Color the first $m$ cycles, or all cycles if fewer exist. Test only bypass cycles contained in the colored labels. Write $q_{n,m}$ for the probability that a partial coloring passes, and $r_m$ for the fraction of labels left uncolored. For one fixed assignment, extend it by coloring the remainder red. Conditional on $\pi$, the probability that the partial assignment passes and its extension fails is at most $r_m$. Only the red exclusion can change. By Lemma~\ref{hits}, the red avoidance probability decreases by $r_m$ when the red set grows by $nr_m$ labels. Take the union bound before choosing an assignment. This gives
\begin{equation}\label{trunc}
 0\le q_{n,m}-q_n\le \E\min(1,2^m r_m)
 \le 2^{m/2}\E\sqrt{r_m}\le (2\sqrt{2}/3)^m.
\end{equation}
For the last bound, the cycle of the least remaining label has uniform size on $1,\ldots,b$ if $b>0$ labels remain. This follows by counting the ordered companions of that label. The permutation of the residual labels is uniform. The conditional mean of the square root of the new fraction of the $b$ labels is at most
\[
 \frac1b\sum_{j=0}^{b-1}\sqrt{j/b}\le \int_0^1\sqrt{x}\,dx=2/3.
\]
Once no labels remain the fraction stays zero.

For fixed $m$, generate the successive sizes as $\lceil bU_i\rceil$ with independent $U_i$ uniform on $(0,1)$, using zero when $b=0$. The first $m$ size fractions and the remainder converge almost surely to $x_i=U_i\prod_{j<i}(1-U_j)$ and $r=\prod_{j\le m}(1-U_j)>0$. Conditional on the blocks, only their sizes affect the partial coloring test.

To compute the probability that every coloring in a nonempty family $\mathcal F$ passes, consider $\sigma$ first. A cycle is forbidden if its labels are red in at least one coloring in $\mathcal F$. Let $w_\ell$ be the probability of that event for $\ell$ independent draws of block indices with masses $x_i$ and uncolored mass $r$. For a fixed length cutoff $L$, the count of forbidden cycles has limiting factorial moments $(\sum_{\ell\le L}w_\ell/\ell)^j$ of every fixed order $j$. For each ordered list of lengths with total $b$, choose distinct labels and divide by each cycle length for rotation. The factor $(n)_b$ cancels the wiring probability $1/(n)_b$. Bounded sampling without replacement gives the independent-draw limit. Bonferroni inequalities give limiting probability $\exp(-\sum_{\ell\le L}w_\ell/\ell)$ of no such cycle. The expected number of longer forbidden cycles is at most $\sum_{\ell>L}(1-r_m)^\ell/\ell$. This bound tends to zero as $L\to\infty$ after $n\to\infty$.

Thus the limiting red avoidance probability is
\[
 A_R(\mathcal F,x)=\prod_{\varnothing\ne J\subseteq\mathcal F}
 \left(1-\sum_{i\text{ red in every }f\in J}x_i\right)^{(-1)^{|J|+1}}.
\]
This follows from inclusion--exclusion for $w_\ell$ and the series for $-\log(1-z)$. Define $A_S$ by using blue instead of red. Independence gives the product $A_RA_S$ for the common passing event. Inclusion--exclusion over the family of all $2^m$ colorings and bounded convergence now give a limit $p_m$ of $q_{n,m}$. By \eqref{trunc}, the limsup and liminf of $q_n$ differ by at most $(2\sqrt{2}/3)^m$ for every $m$. Hence $q_n\to p$, with $0\le p_m-p\le(2\sqrt{2}/3)^m$.

\section{Bounds on the limit}\label{bounds}
\paragraph{Lower bound.}
For a block $C$ of size $s$ chosen using only $\pi$, try $R=C$ and $R=C^c$. With $x=s/n$, each choice works with probability $x(1-x)$. For both to work, each bypass must miss both sets. By Lemma~\ref{hits} and inclusion--exclusion, this has probability $(s(n-s)/(n)_2)^2$. These formulas include the empty complement for $n\ge2$. The probability that at least one choice works converges uniformly to
\[ f(x)=2x(1-x)-x^2(1-x)^2. \]
First choose the block containing label 1. Its size is uniform, so the limiting bound is $\int_0^1 f(x)\,dx=3/10$. Improve the choice by taking the larger block containing 1 or 2. For positive $s,t$ with $s+t\le n$, the probability that these labels are in distinct blocks of sizes $s,t$ respectively is $1/(n(n-1))$. Given the first block size $s$, label 2 lies outside with probability $(n-s)/(n-1)$. Its block size is then uniform on $1,\ldots,n-s$. Since $f(y)\ge f(x)$ on $x\le y\le 1-x$, the limiting gain is
\[
 \int_0^{1/2}\int_x^{1-x}(f(y)-f(x))\,dy\,dx=\frac{17}{480}.
\]
This gives $p\ge161/480$.

\paragraph{Upper bound.}
Let $Z$ count blocks hit by both bypasses. Each such block forbids both colors. The expected number of blocks of size $s$ is $1/s$. For positive $s,t$ with $s+t\le n$, the expected number of ordered distinct blocks of sizes $s,t$ is $1/(st)$. Both facts follow by choosing the distinct labels and dividing by the cycle lengths for rotation. Lemma~\ref{hits} gives
\[
 \E Z=\sum_{s=1}^n\frac{s}{n^2}\longrightarrow\frac12,\qquad
 \E\binom Z2=\frac12\sum_{s+t\le n}\frac{st}{(n)_2^2}
 \longrightarrow\frac1{48}.
\]
Bonferroni gives a limiting lower bound $1/2-1/48$ on failure.

For an additional failure event, take two distinct blocks $C,D$ of sizes $s,t$ and let the rest $F$ have size $z=n-s-t$. Require $\tau$ to hit $C,D$ and miss $F$. Require $\sigma$ to miss $C,D,F$ separately but hit $C\cup D$. The two blocks must both be red, which violates the red exclusion. Here $Z=0$. The pair is unique because $\tau$ hits exactly those two blocks and $\sigma$ hits none individually. Reversing the roles of the bypasses gives disjoint events.

Each requirement has probability $st/(n)_2-stz/(n)_3=st(s+t-2)/(n)_3$ for $n\ge3$. For $\tau$, subtract the three-set hit probability from the two-set hit probability. For $\sigma$, subtract the probability of missing $C\cup D,F$ separately from that of missing $C,D,F$ separately. The calculation also holds for $z=0$. By independence and the ordered block count, the extra failure probability tends to
\[
 \lim_{n\to\infty}\sum_{s+t\le n}\frac{st(s+t-2)^2}{(n)_3^2}
 =\int_0^1\int_0^{1-x}xy(x+y)^2\,dy\,dx=\frac1{36}.
\]
The two bypass orders cancel the factor $1/2$ for unordered block pairs. Thus $p\le1-1/2+1/48-1/36=71/144$. Since $q_n\to p$ and $u_{1,n}\to1$, \eqref{sandwich} proves Theorem~\ref{main}.

\section{Simple bases}\label{connected}
\begin{theorem}\label{simple}
The limit $p$ of Theorem~\ref{main} also occurs for the explicit simple graph on 18 vertices and the simple bipartite graph on 22 vertices below. For each fixed integer $r\ge3$, it occurs for the explicit simple $r$-vertex-connected graphs of orders $2r+18$ and $4r+22$ below. The latter is bipartite.
\end{theorem}

\subsection{Two small bases}
Replace the three parallel edges in Figure~\ref{base} by $K_{3,3}$ on $a_1,a_2,a_3$ and $b_1,b_2,b_3$. Add a path of length two between $a_i$ and $b_i$ for $i=2,3$. This gives $12+4+2=18$ vertices. To get the 22-vertex graph, lengthen the bypasses and the paths at $a_2b_2,a_3b_3$ to length three. All path interiors are distinct. In the latter graph give the $a_i$ the bipartition color of 3 and the $b_i$ that of 6. Each edge of $K_{3,3}$ goes between the colors, and the path lengths permit alternating colors along every added path.

For both graphs the bypasses and connections to $a_1,b_1$ are still forced. Composing the added edge maps along a path gives an independent uniform endpoint bijection. Thus the coloring criterion and its probability $q_n$ are unchanged. For the lower bound choose a valid coloring before exposing any ordinary $a_i b_j$ edge. Extend its paths to the $a_1,b_1$ fibres. For $i=2,3$, use the lifted paths with endpoints over $a_i,b_i$ to complete the cover.

Contract each path with ends over $a_i,b_i$ to a point of type $i$. Direct the unexposed edges from the $a$ end to the $b$ end. As in the multigraph, endpoint relabeling preserves independence and uniformity. Each ordered pair of types now has one uniform bijection. This includes a loop at each base type, from the ordinary edge $a_i b_i$. Let $u_{3,n}$ be the probability that this directed lift has a directed Hamilton cycle. By Lemma~\ref{paths} and expansion of a directed cycle, we obtain
\begin{equation}\label{sandwich-simple}
 q_nu_{3,n}\le\Prb(L_n(G)\text{ is Hamiltonian})\le q_n.
\end{equation}
Theorem~\ref{directed-three} proves that $u_{3,n}\to1$. Therefore both simple examples have the same limit as the multigraph.

\subsection{High vertex connectivity}
The independent set in each replacement below has just enough incident edges available to a Hamilton cycle. Equality in this count forces the two links to the old graph.

\paragraph{Simple graphs.}
Delete the middle vertex between 3 and $a_1$ in the 18-vertex graph. Insert an independent set $P_0$ of size $r+1$ and a set $Q_0$ of size $r$. Make every vertex of $Q_0$ universal, including all edges within $Q_0$. Add one link from 3 and one from $a_1$ to distinct members of $P_0$. These are the only edges between $P_0$ and the old vertices. The order is $2r+18$. Deleting fewer than $r$ vertices leaves a universal vertex. A member of $P_0$ outside the links has degree $r$.

The $P_0$ fibres require $2(r+1)n$ cycle incidences. At most $2rn$ come from $Q_0$ and at most $2n$ from the links. Equality forces the links in full and uses all cycle incidences at $Q_0$. The other edges at $Q_0$ cannot change the old degree-two conditions. Therefore $\good_n$ is still necessary.

For sufficiency, fix an alternating spanning path in $K_{r+1,r}$ whose ends are the designated vertices of $P_0$. Put those vertices first and last in the list of $P_0$. Insert a different member of $Q_0$ in each gap. Include the two links. The lift of this path covers all new vertices and gives a uniform endpoint bijection independent of the ordinary $a_i b_j$ edges. This gives the lower bound of \eqref{sandwich-simple}.

\paragraph{Bipartite graphs.}
In the 22-vertex graph replace the two middle vertices on the paths $3$ to $a_1$ and $6$ to $b_1$. They have opposite colors. For each, use a disjoint complete bipartite graph on $P_i,Q_i$ of sizes $r+1,r$. Give $P_i$ the deleted color and add the two links as above. Join each $Q_i$ to every surviving old vertex of the opposite color and join $Q_1$ completely to $Q_2$. The order is $4r+22$.

After fewer than $r$ deletions, the two remaining $Q$ sets form a connected complete bipartite graph. Every other remaining vertex has a neighbor in that graph. A member of $P_i$ outside the two links has degree $r$. The same incidence count and spanning-path choice apply to each replacement separately. They give \eqref{sandwich-simple} and finish the proof of Theorem~\ref{simple}.

All the bases in Theorems~\ref{main} and~\ref{simple} are non-Hamiltonian. At $n=1$ both bypasses hit the sole block, so the necessary coloring criterion fails. The zero--one question for Hamiltonian bases is not settled by these examples.

\section{Directed lifts of the looped complete digraph}\label{completion}
Let $D_3$ have vertex set $\{1,2,3\}$ and one arc $(i,j)$ for each ordered pair, including $i=j$. Its random directed $n$-lift uses an independent uniform bijection from the tail fibre to the head fibre on every arc. The same rule applies to loops.

\begin{theorem}\label{directed-three}
The random directed $n$-lift of $D_3$ has a directed Hamilton cycle with probability tending to one.
\end{theorem}

Frieze's Problem~60 asks about $\vec K_3$ \cite[Section~6.5]{survey}. The complete digraph in the cited work of Chebolu and Frieze uses arcs between distinct vertices \cite{chebolu}. It has six arcs at order three. Theorem~\ref{directed-three} instead uses all nine arcs and does not assert the loopless statement.

A directed cycle cover uses one incoming and one outgoing arc at each lifted vertex. We count covers with prescribed numbers of arcs of each type. Then a tour count gives the probability that one or both marked covers form a single cycle. Short cycle counts account for the variance that remains. We give the full calculation for $D_3$.

\subsection{The cover moments}
Let $N=3n$ and $m=9$. Split each base type into an outgoing and an incoming copy. Each arc gives one edge joining its two copies, so the split graph $H$ is $K_{3,3}$. The two copies of a lifted point carry the same point label. An incidence of $H$ is a pair $(v,e)$ with $v$ an endpoint of $e$. Let $B$ be the matrix on incidences whose step crosses the current edge and chooses a different edge at the far vertex. Each possible step has entry 1. All other entries are zero.

Prescribe arc counts $a_e=n/3+O(1)$ that sum to $n$ at every split vertex. Partition the edges into the three perfect matchings $\{(i,i+j):i\in\{1,2,3\}\}$ for $j=0,1,2$, with indices modulo three. Assign $\lfloor n/3\rfloor$ to every edge. Add 1 on the first $n\bmod3$ matchings.

At each split vertex, assign its $n$ points to its three edges with these counts. This gives $n!/\prod_{e\ni v}a_e!$ assignments at $v$. For a fixed assignment, the map on each edge must send the $a_e$ selected tail points to the $a_e$ selected head points. The probability is $a_e!(n-a_e)!/n!=1/\binom{n}{a_e}$. The edge maps are independent. A compatible assignment gives exactly one cover, and each cover specifies its assignment. Let $Y$ count these covers and $X$ count those consisting of one cycle. Thus
\begin{equation}\label{ey}
 \E Y=\frac{\prod_{v\in V(H)}(n!/\prod_{e\ni v} a_e!)}{\prod_e\binom{n}{a_e}}.
\end{equation}
Weighting the lift distribution by $Y/\E Y$ and marking a uniformly chosen counted cover defines the one-cover law. Equivalently, select the assignments independently and uniformly. Wire the selected and unselected pools on each edge by independent uniform bijections.

\begin{proposition}\label{second}
With the prescribed counts above,
\[
 \frac{\E Y^2}{(\E Y)^2}\longrightarrow \det(I-B/4)^{-1/2}.
\]
Under weighting by $Y^2/\E Y^2$, mark a uniformly chosen ordered pair of counted covers. Under this two-cover law the local joint frequency tables converge to the product of two uniform laws. Any fixed positive deviation has exponentially small probability.
\end{proposition}
\begin{proof}
Start with two independent assignments at each split vertex. At $v$, order its three incident edges and let $nQ$ be the joint count table. Both margins have counts $a_1,a_2,a_3$. There are $n!/\prod_{i,j}(nQ_{ij})!$ ways to place the pair labels. Divide by the square of the number of assignments to get the table mass
\[
 t_v(Q)=\frac{\prod_i(a_i!)^2}{n!\prod_{i,j}(nQ_{ij})!}.
\]
The overlap count for edge $e$ is its diagonal count $k_e=nQ_{ee}$. Its marginal mass is
$b_e(k)=\binom{a_e}{k}\binom{n-a_e}{a_e-k}/\binom n{a_e}$.
Both assignments can be compatible only if the overlaps agree at both ends of each edge. For such an edge let $a=a_e$ and $k=k_e$. Its four classes have sizes $k,a-k,a-k,n-2a+k$. The ratio of the joint compatibility probability to the square of the one-assignment probability is
\[
 \frac{k!\,(a-k)!^2\,(n-2a+k)!}{n!}\binom{n}{a}^{\!2}
 =\frac{1}{b_e(k)}.
\]
The left side counts bijections that map each tail class to the matching head class. Multiplying at independent edges and summing over assignments yields
\begin{equation}\label{sumtables}
 \frac{\E Y^2}{(\E Y)^2}=\sum_{\text{agreeing tables}}
 \frac{\prod_v t_v(Q_v)}{\prod_e b_e(k_e)}.
\end{equation}
Given the tables in the two-cover law, their placements are independent and uniform at the split vertices. Independent uniform bijections wire the four classes of each edge.

\paragraph{Entropy bound.}
For the local proportion vector $p_v=(a_i/n)_i$, denote it by $p$ in this paragraph. Let $I(Q)=\sum Q_{ij}\log(Q_{ij}/(p_i p_j))$. Let $I_i$ be the mutual information of the two indicators of label $i$. We use $0\log0=0$. Uniformly for large $n$ and some $c_0>0$,
\begin{equation}\label{gap}
 I(Q)-\tfrac12\sum_i I_i\ge c_0\|Q-pp^{\mathsf T}\|^2,
\end{equation}
where the norm is Euclidean on the cells.
For probability vectors $q,p$ on three labels, let $D(q\|p)$ be their relative entropy and $D_i$ the binary relative entropy at coordinate $i$. Direct expansion gives
\begin{align*}
 2D(q\|p)-\sum_i D_i&=F(q)-F(p)-\nabla F(p)\cdot(q-p),\\
 F(q)&=\sum_i[q_i\log q_i-(1-q_i)\log(1-q_i)].
\end{align*}
At $p=(1/3,1/3,1/3)$ the linear term vanishes on the simplex. The center is the unique minimum of $F$. On the boundary $F=0$ and at the center $F=\log(3/4)<0$. An interior minimizer has equal coordinates: averaging two unequal coordinates $x>y$ decreases $F$, since $x+y<1$ and $\log(x(1-x)/(y(1-y)))>0$. The Hessian at the center is $(3/2)I$. Taylor's formula near the center and compactness away from the center give a lower bound $c\|q-p\|^2$ uniformly for $p$ close to the center and all $q$.

For each first label $j$, let $q^{(j)}$ be the row $Q_{j,\cdot}/p_j$. The weighted sum of $D(q^{(j)}\|p)$ with weights $p_j$ is $I(Q)$. For each fixed $i$, the weighted sum of $D_i(q^{(j)}\|p)$ is the mutual information of the first label and the indicator of second label $i$. Group the first label according to whether it is $i$. Convexity of binary divergence gives a lower bound $I_i$ on that sum. The weighted sum of squared deviations is $\sum_{ij}(Q_{ij}-p_i p_j)^2/p_i\ge\|Q-pp^{\mathsf T}\|^2$. This proves \eqref{gap}.

\paragraph{Lattice and tails.}
Before imposing nonnegativity, use the four upper-left counts as free integer coordinates. Replace them by the three diagonals and the $(1,2)$ count. The $(3,3)$ count equals $2a_3-n$ plus the sum of the four old counts. This formula recovers the omitted $(2,1)$ count by integer subtraction. Thus the change has determinant of absolute value one. Identifying the two diagonals of the same edge leaves $m$ overlap coordinates and one extra cell per split vertex. The dimension is $d_0=m+6$.

Stirling bounds make each summand in \eqref{sumtables} at most a polynomial in $n$ times
\[
 \exp[-n\textstyle\sum_v(I(Q_v)-\tfrac12\sum_i I_i(Q_v))].
\]
To see the bound, use $\log b!=b\log b-b+O(\log(n+1))$ for $0\le b\le n$, with zero contribution from $b\log b$ at zero. The resulting exponents are $-nI(Q)$ in $t_v$ and $-nI_e$ in $b_e$, where $I_e$ is the indicator mutual information. Each $I_e$ occurs at both ends of $e$. There are at most $(n+1)^{d_0}$ tables. By \eqref{gap}, the mass outside any fixed $\epsilon$-neighborhood of the products is at most a polynomial times $\exp(-c_0 n\epsilon^2)$.

Choose $\epsilon$ so that all cells and status classes have linear size inside the neighborhood. Stirling's formula there gives
\[
 t_v(Q)=\frac{1+O(n^{-1})}{(2\pi n)^2}
 \frac{\prod_i p_i}{\sqrt{\prod_{i,j}Q_{ij}}}\exp(-nI(Q)).
\]
The corresponding two-by-two formula has prefactor $(2\pi n)^{-1/2}$ and uses the two indicator margins. The remaining square-root factors are bounded above and below by positive constants. Thus the summand is at most
\[
 C n^{-d_0/2}\exp\bigl(-c_0 n\textstyle\sum_v\|Q_v-p_vp_v^{\mathsf T}\|^2\bigr).
\]
Center the free counts at their product values and divide by $\sqrt n$. Every free coordinate is a cell of some table. Thus $n$ times the sum of squared table deviations bounds the squared norm of the scaled coordinates. Put a cube of side $n^{-1/2}$ at each scaled lattice point, including for noninteger centers. Norms in each cube differ by at most $\sqrt{d_0/n}$. Hence the sum of the bound outside a box of radius $M$ is bounded by a constant times a Gaussian integral outside radius $M-1$ for large $n$. This tends to zero as $M\to\infty$.

\paragraph{Gaussian integral.}
Set $s_0=2/9$ and $x_e=(k_e-a_e^2/n)/(s_0\sqrt n)$. For positive definite $K$, write $\phi_K$ for the centered normal density of covariance $K$, with $\phi_1$ in dimension one. At a split vertex the three scaled overlaps have limiting covariance
\[
 G_0=\tfrac34 I_3+\tfrac14\one\one^{\mathsf T}.
\]
Put $z=\sqrt n(Q-pp^{\mathsf T})$. Its row and column sums vanish. Taylor expansion of the entropy gives
\[
 nI(Q)=\frac12\sum_{ij}\frac{z_{ij}^2}{p_i p_j}+O_M(n^{-1/2})
       =\frac92\sum_{ij}z_{ij}^2+O_M(n^{-1/2})
\]
on bounded boxes of radius $M$. The linear term cancels because the cell deviations sum to zero. The Stirling prefactor converges after multiplication by $n^2$. Its limit normalizes the density in the four free coordinates: the masses sum to one, and the preceding tail bound applies with $I(Q)$ alone by \eqref{gap}. Euclidean volume on the zero-margin subspace differs from free-coordinate volume by a constant. In Euclidean volume the Gaussian is the orthogonal projection of nine independent normals of variance $1/9$. Left and right projection by $I-\one\one^{\mathsf T}/3$ gives covariance $(\one_{i=j}-1/3)^2/9$ between $z_{ii}$ and $z_{jj}$. Dividing by $s_0^2$ gives $G_0$.

For the two-by-two table write $p=a_e/n$ and let $d=k_e/n-p^2$. The four deviations from the product table are $d,-d,-d,d$. The quadratic entropy term is $d^2/(2p^2(1-p)^2)$ with error $O(|d|^3)$. At the product, the square-root factor in the two-by-two Stirling formula is $1/(p(1-p))$. Since $p(1-p)=s_0+O(n^{-1})$, the mass on bounded boxes is $(s_0\sqrt n)^{-1}(\phi_1(x_e)+o(1))$ uniformly.

Scale each extra count by $1/\sqrt n$ after centering. Real centers translate the lattice only. On bounded boxes the mesh factor for each of the six local densities is $(s_0\sqrt n)^{-3}n^{-1/2}$. Inverse edge masses contribute $m$ factors $s_0\sqrt n$. Their product is the global lattice mesh $(s_0\sqrt n)^{-m}n^{-3}$. All coordinates in a fixed scaled box are feasible for large $n$ because product cells have linear size. The normalized summand converges uniformly on such boxes. The Gaussian tail bound extends the Riemann limit to the entire space. Each extra coordinate occurs in one density, and integrating it gives the three-coordinate marginal $\phi_{G_0}$. The limit is
\[
 \int_{\mathbb R^m}\frac{\prod_v\phi_{G_0}(x_{\partial v})}{\prod_e\phi_1(x_e)}\,dx
 = (\det\mathcal K\det D_0)^{-1/2},\qquad
 D_0=U^{\mathsf T}\mathcal K^{-1}U-I_m.
\]
Here $x_{\partial v}$ lists the three incident coordinates, $\mathcal K$ has one block $G_0$ per split vertex, and $U$ duplicates each edge coordinate onto its two incidences. The matrix $D_0$ is positive definite because $U^{\mathsf T}U=2I_m$ and $\lambda_{\max}(G_0)=3/2$.

Let $F_0$ exchange opposite incidences. Then $UU^{\mathsf T}=I+F_0$ and $\det(F_0)=(-1)^m$. The identity $\det(I+AB)=\det(I+BA)$ gives
\[
 \det\mathcal K\det D_0=(-1)^m\det(\mathcal K-UU^{\mathsf T})
 =\det(I-(\mathcal K-I)F_0)=\det(I-B/4),
\]
where $(\mathcal K-I)F_0=B^{\mathsf T}/4$. The limit is positive. The earlier bound outside the fixed neighborhood divided by this limit gives the claimed exponential concentration.
\end{proof}

\subsection{Joining paths into a cycle}\label{join}
Suppose $s$ labeled directed paths have start and end types. Zero-length paths are allowed. Let $A_{ij}$ count the paths with types $i,j$. Assume the row sum and column sum at each type $i$ agree, with common value $L_i>0$ after dropping empty types. Independently match ends of each type to starts of that type by a uniform bijection.

\begin{lemma}\label{tour}
Let $W=\diag(L_i)^{-1}A$. Let $d(W)$ be the coefficient of $z$ in $\det((1+z)I-W)$. The probability of a single cycle is $d(W)/s$ and is at most $1/\max_i L_i$.
\end{lemma}
\begin{proof}
Treat the paths as labeled arcs between types. Fix a first arc at a root type $r$. A successful wiring gives a unique Euler tour starting with this arc. The last outgoing arc at each nonroot type gives a tree directed toward $r$. Indeed, following a last exit to another nonroot must lead to a later last exit.

Conversely, fix such a tree and orders of the outgoing arcs that respect the last exits and the first arc. Following the orders can stop only at $r$, by balance. If arcs remain unused, the remaining arcs form a balanced graph. At a nonroot with unused arcs the last exit is unused. Thus unused exits propagate along the tree to $r$, where the process has exhausted the exits. This is impossible.

The tour count is $t_r\prod_i(L_i-1)!$, with $t_r$ the tree count. There are $\prod_i L_i!$ wirings. The principal cofactor at $r$ of $\diag(L_i)-A$ equals $t_r$. For this claim, expand by choosing one outgoing arc per nonroot row. The chosen row for $i\to j$ is $e_i^{\mathsf T}-e_j^{\mathsf T}$ restricted to nonroot columns. Choices containing a cycle give dependent rows. Tree choices give determinant one after ordering by distance. Since the wiring count does not depend on the root, $t_r$ is root independent. Summing principal cofactors of $I-W$ gives $d(W)=\sum_r L_r t_r/\prod_i L_i$, proving the formula. Choosing a root with maximal $L_r$ and using $t_r\le\prod_{i\ne r}L_i$ proves the bound.
\end{proof}

Index the path types by the $m$ arcs of $D_3$, using the missing incoming arc type at the start and the missing outgoing arc type at the end. Put
\[
 P_{ef}=\tfrac13\one_{\{\mathrm{head}(e)=\mathrm{tail}(f)\}},\qquad
 J=\one\one^{\mathsf T}/m.
\]
The matrix $P$ is doubly stochastic. There is exactly one intermediate arc from the head of $e$ to the tail of $f$. Hence $P^2=J$. On the subspace orthogonal to $\one$, $P^2=0$. The eigenvalues are one copy of 1 and $m-1$ copies of 0. Thus $d(P)=1$ and $\tr(P^\ell)=1$ for each $\ell\ge1$.

In the one-cover law every point initially forms a path of length zero. For a pair of compatible types $e,f$, count points with incoming label $e$ and outgoing label $f$. The two uniform subsets are independent, of sizes $a_e,a_f$. Their intersection has mean $a_ea_f/n$ and variance at most $n$. Thus $\E|W_{ef}-P_{ef}|=O(n^{-1/2})$ after division by $L_e=a_e$. For incompatible pairs both entries are zero. The coefficient $d$ is a polynomial and has bounded first derivatives on $[0,1]^{m\times m}$. Hence $\E d(W)=1+O(n^{-1/2})$. By Lemma~\ref{tour} and the definition of the one-cover law,
\begin{equation}\label{jx}
 \E X/\E Y=\frac{1+O(n^{-1/2})}{N}.
\end{equation}

\subsection{Joining both covers}\label{twocovers}
Under the two-cover law, mark the two covers red and blue. The event that they are both Hamilton cycles has probability $\E X^2/\E Y^2$. We estimate it by exposing tables, placements, and then common bijections, in that order.

\paragraph{Exceptional tables.}
Set $\eta_n=n^{-1/4}$. Keep tables for which every $\|Q_v-p_vp_v^{\mathsf T}\|\le\eta_n$. For an omitted table, \eqref{gap} gives a factor at most $\exp(-c_0\sqrt n)$ in \eqref{sumtables}. The other factors and the number of tables have polynomial upper bounds in $n$. Normalize by the second-moment ratio, which is bounded away from zero by Proposition~\ref{second}. Thus the exceptional probability is at most
\[
 C n^A\exp(-c_0\sqrt n)=o(n^{-2})
\]
for constants $C,A$. Bound the joint success probability by one on these tables.

\paragraph{Exceptional placements.}
Fix a retained table at every split vertex. At an original type, the incoming and outgoing pair labels have independent uniform placements. For any incoming pair of count $b$ and outgoing pair of count $d$, their intersection count $M$ is hypergeometric. Its mean and variance are
\[
 \E M=bd/n,\qquad
 \operatorname{Var}(M)=d\frac{b}{n}\left(1-\frac{b}{n}\right)\frac{n-d}{n-1}\le n
 \quad(n>1).
\]
Thus each four-label frequency differs from its conditional mean by more than $\eta_n$ with probability at most $n^{-1/2}$. There are only $3\cdot 3^4$ such frequencies. The exceptional placement probability is $O(n^{-1/2})$, uniformly on retained tables. On each retained placement the four-label frequencies are $1/81+O(\eta_n)$, since the two marginal pair frequencies are $1/9+O(\eta_n)$.

To convert this placement probability into a joint success bound, retain the tables but allow all placements. Expose the common bijections only. The common subgraph has indegree and outdegree at most one. Its components are directed paths, including isolated points, and directed cycles. On the retained tables each common class has size $k_e=n/9+O(n\eta_n)$. The number of path components does not depend on the placement or the common maps. It is the number of points minus the number of common arcs, since each path contributes one to this difference and each cycle contributes zero. In particular, with $c=1/3$,
\[
 s'=N-\sum_e k_e=\sum_e(a_e-k_e)=(1-c)N+O(n\eta_n).
\]
If there is a common cycle, joint success is impossible: the cycle is already closed in each cover, and exclusive arcs remain. Otherwise contract each path. For each cover use its exclusive incoming arc for the start type and its exclusive outgoing arc for the end type. There are $a_e-k_e$ ends and the same number of starts of each type $e$. The red and blue exclusive maps are independent conditional on the common maps. Lemma~\ref{tour} bounds each tour probability by $m/s'$. Hence joint success has probability at most $m^2/(s')^2=O(n^{-2})$ on all these placements and common maps. The exceptional placements contribute $O(n^{-5/2})$ to joint success. This bound does not require an $o(n^{-2})$ bound on their placement probability alone.

\paragraph{Common cycles.}
From now on keep both tables and placements. Consider a rooted cyclic arc word of length $\ell$. At each position the incoming red and blue choices must match the prescribed incoming arc. The outgoing choices must both match the prescribed outgoing arc. There are $n(1/81+O(\eta_n))$ points with those labels. Exclude at most $\ell-1$ earlier points at each choice. If an arc type is required $b_e$ times, the wiring factor is $1/(k_e)_{b_e}$. For a fixed word the product tends to $9^{-\ell}$, with relative error $O_\ell(\eta_n)$ uniform in tables and placements. This is the product of the transition entries of $cP$ along the word. Count all words and divide by $\ell$ for the root. The limiting mean is $\tr((cP)^\ell)/\ell=c^\ell/\ell$.

Distinct common cycles cannot intersect because the common indegree and outdegree are at most one. For each fixed ordered list of cycle lengths use the same count, excluding points in all preceding cycles. The wiring factors have bounded indices. Thus every fixed joint factorial moment tends to the corresponding product of Poisson factorial moments, uniformly on the retained placements. In particular the probability of no cycles through length $L$ tends to $\exp(-\sum_{\ell\le L}c^\ell/\ell)$. This last limit follows by the upper and lower Bonferroni sums for the total count through $L$ and convergence of the exponential series.

For longer cycles, start at any point with a common outgoing arc. Follow the common maps until the walk stops or closes. Each new target is uniform in the unused part of its head pool. Its size before exploration is $k_e\ge n/10$ for large $n$. The fraction with a common outgoing arc is $c+O(\eta_n)\le1/2$. This follows by summing the three matching outgoing label pairs for the fixed common incoming pair. In the first $t_n=\lfloor n/40\rfloor$ steps at most $n/40$ targets can have been used in any pool. A step continues without closing with probability at most $(k_e/2)/(3k_e/4)=2/3$. Set $\rho=2/3$. The chance to close at the start on any such step is at most $1/(k_e-n/40)=O(n^{-1})$. A previously visited point other than the start is not available because it has already used its common incoming port.

For $L<\ell\le t_n$, closing on step $\ell$ has probability at most $C\rho^{\ell-1}/n$ from a fixed start. The total probability for these lengths over all starts is at most $CN\rho^L/(n(1-\rho))$. A cycle longer than $t_n$ requires $t_n$ consecutive steps without closure or termination. The chance from all starts is at most $N\rho^{t_n}$. These bounds are uniform. Take $n\to\infty$ at fixed $L$, then $L\to\infty$, to obtain
\begin{equation}\label{noc}
 \Prb(\text{no common cycle})\longrightarrow
 \exp(-\textstyle\sum_{\ell\ge1}c^\ell/\ell)=1-c.
\end{equation}

\paragraph{Contracted path types.}
Start at a uniform red-exclusive incoming port of type $e$. Its incoming red label is $e$ and its blue label differs. For a fixed pair of outgoing labels, sum $1/81+O(\eta_n)$ over the two possible blue incoming labels and divide by the start pool frequency $2/9+O(\eta_n)$. The resulting conditional frequency is $1/9+O(\eta_n)$. After crossing a common arc, the incoming pair is fixed and equal. For a fixed outgoing pair, divide its frequency $1/81+O(\eta_n)$ by the common head pool frequency $1/9+O(\eta_n)$. The same outgoing pair frequencies result before removing used targets. Along any history with at most $L$ exposed matches, each pool loses at most $L$ points. Thus the next outgoing pair has probability $1/9+O(\eta_n+L/n)$ uniformly on a fixed compatible pair.

In the limit, the outgoing red type has the transition $P$, and its status is common with probability $c$, independently of that type. When the outgoing type is common, follow it. When it is exclusive, record the terminal type. A start with no common incoming arc cannot reach a common cycle. Up to $L$ decisions, the probability of each specified history converges uniformly to the probability in the limiting transition model. There are finitely many such histories. The chance that the path has not stopped is at most $\rho^{L-1}$ for fixed $L\le t_n$, using the bound on continuation after its first step. Let $L\to\infty$. The terminal law from start type $e$ tends to row $e$ of
\[
 K=(1-c)\sum_{j\ge1}c^{j-1}P^j=(1-c)P+cJ.
\]
Let $W_R$ be the row-normalized red path matrix, counting only path components. Conditional on the common maps, $W_R(e,f)$ is the probability of terminal type $f$ from a uniform red start of type $e$. Its square is the probability that both of two independent such starts end at $f$. To estimate this square, explore both paths to depth $L$. The second start hits an already exposed point with probability $O_L(n^{-1})$ because its pool has linear size. At every subsequent exposure the unused head pool has linear size. The chance to hit any of the at most $2L+2$ points already seen is $O_L(n^{-1})$. Thus collisions have total probability $O_L(n^{-1})$. On histories without collisions, the same outgoing-pair estimate applies with $2L$ used targets instead of $L$. The joint distribution of the two truncated histories converges to the product limit. The chance that either history exceeds $L$ has upper bound $2\rho^{L-1}$. Let $L\to\infty$. The first and second moments of $W_R(e,f)$ tend to $K_{ef}$ and $K_{ef}^2$. The variance vanishes, uniformly on the retained placements. The identical argument with the two labels exchanged gives convergence in probability of $W_B$ to $K$ for blue. Neither argument conditions on having no common cycle.

Since $P^2=PJ=JP=J$ and $J^2=J$, we have $K^2=J$. The matrix $K$ is doubly stochastic, so as for $P$ the coefficient $d(K)$ is one. The two $d$ factors converge to one in probability by continuity of the coefficient in the matrix entries. They are bounded between zero and $m$ by the tour lemma. Their product converges in mean to one, uniformly on retained placements. If $A$ is the event of no common cycle, then
\[
 \left|\E[\one_A d(W_R)d(W_B)]-\Prb(A)\right|
 \le \E|d(W_R)d(W_B)-1|=o(1).
\]
This avoids an independence assumption between path types and cycle counts. Conditional independence of the exclusive maps gives the joint success probability on a retained placement as $(1-c+o(1))/(s')^2$ by \eqref{noc}. The retained tables and placements have total probability $1-o(1)$. Add the $o(n^{-2})$ contribution from exceptional tables and the $O(n^{-5/2})$ contribution from exceptional placements. Since $s'=(1-c)N+o(n)$ uniformly, this gives
\[
 \frac{\E X^2}{\E Y^2}\sim\frac{1-c}{((1-c)N)^2}.
\]
Combining Proposition~\ref{second} with \eqref{jx} gives
\begin{equation}\label{secondX}
 \frac{\E X^2}{(\E X)^2}\longrightarrow
 \mathcal R:=\frac1{1-c}\det(I-B/4)^{-1/2}.
\end{equation}

\subsection{Short cycles and the remaining variance}\label{short}
We use small subgraph conditioning as in \cite{rw}. Count directed simple cycles of lengths $\ell\ge1$, including loops. Also count undirected simple cycles of even lengths $\ell\ge2$ in the bipartite split. In this family require distinct original lifted points after identifying the two split copies. Call these cycles alternating. Each lifted arc retains its base name.

For a fixed list of lengths and families, the counts under the original law converge jointly to independent Poisson variables with means $\lambda$. Under weighting by $X/\E X$ the limits have means $\lambda(1+\delta)$. The parameters are
\[
\begin{array}{lcc}
\toprule
\text{Family and length}&\lambda&\delta\\
\midrule
\text{Directed, }\ell\ge1&3^\ell/\ell&-3^{-\ell}\\
\text{Alternating, even }\ell\ge2&\tr(B^\ell)/(2\ell)&2^{-\ell}\\
\bottomrule
\end{array}
\]
Omit zero means. We verify the parameters and independence below.

\paragraph{Original law.}
For directed cycles there are $\tr((3P)^\ell)=3^\ell$ rooted arc words. For alternating cycles there are $\tr(B^\ell)$ rooted oriented words. Divide by $\ell$ in the first case and $2\ell$ in the second to remove roots and directions. At fixed length a word gives $n^\ell(1+O_\ell(n^{-1}))$ point assignments. Indeed, each position has $n$ choices before excluding at most $\ell-1$ earlier points. If the word uses arc $e$ in $b_e$ positions, it prescribes $b_e$ distinct matches for that arc. The probability is $\prod_e(n)_{b_e}^{-1}=n^{-\ell}(1+O_\ell(n^{-1}))$. This proves the means in the table. The calculation for a list of disjoint cycles with total length $b$ has the same relative error $O_b(n^{-1})$, so its limiting factor is the product of the means.

When cycles intersect, count $E$ distinct arcs and $V$ points in the union. Forget directions but keep arc identities. Each component contains a cycle. A component containing two distinct cycles has cycle rank at least two: the cycles give distinct nonzero vectors in the binary cycle space, so the vectors are independent. An alternating cycle stays simple after identifying split copies by the distinct-point requirement. It cannot be a directed cycle with the same arcs. At each point the alternating cycle uses two arcs on the same split side, whereas a directed cycle uses one on each side. Thus if distinct cycles intersect, $E\ge V+1$. Each intersection pattern has $O_b(n^V)$ point assignments. Its wiring probability is $O_b(n^{-E})$, or zero for inconsistent matches. There are finitely many patterns at fixed $b$, so their total is $O_b(n^{-1})$.

\paragraph{One-cover law.}
For a disjoint list with total length $b$, mark each prescribed arc selected or unselected. At a split vertex that requires $g_i$ occurrences of label $i$ on specified distinct points, the assignment probability is $\prod_i(a_i)_{g_i}/(n)_{\sum_i g_i}$. This is $\prod_i (1/3)^{g_i}(1+O_b(n^{-1}))$. Summing over allowed label choices gives the probabilities of their required statuses. The split assignments are independent. At an arc with $u$ required selected matches and $v$ required unselected matches the wiring factor is $1/[(a_e)_u(n-a_e)_v]$. Compared to the original factor $1/(n)_{u+v}$, this contributes $c^{-u}(1-c)^{-v}(1+O_b(n^{-1}))$. Impossible status patterns have probability zero.

On a directed cycle the two statuses at a point concern different split vertices. In the limit they are independent. Each arc supplies two incidence factors equal to its status probability and divides by that probability once. Summing the product over statuses gives $(c+(1-c))^\ell=1$, with $c^\ell$ from the all-selected case. On an alternating cycle the two constraints at a point concern distinct edges at the same split vertex. In the limit exactly one of three edges is selected uniformly. If the first edge is selected, the second is unselected. If the first is unselected, the two remaining choices are equally likely. The conditional transition matrix, in order unselected, selected, is
\[
 T=\begin{pmatrix}1/2&1/2\\1&0\end{pmatrix}.
\]
The product of the joint status probabilities around the cycle divides by one marginal per arc by the wiring factor. This leaves the product of the conditional transitions along the cycle. Summing over statuses gives $\tr(T^\ell)=1+(-1/2)^\ell$ since the eigenvalues are $1$ and $-1/2$. All selected is impossible because $T$ has a zero at the selected-to-selected entry.

\paragraph{Hamilton-cycle weighted law.}
To obtain this law, condition the marked cover on being one cycle. For a disjoint list of bounded cycles, an all-selected directed cycle makes this impossible once $N>b$. Otherwise the selected prescriptions form paths: a proper subset of a directed cycle breaks it into paths, and selected arcs of an alternating cycle cannot be adjacent. Expose the required matches in their status pools. Conditional on the labels at the prescribed points, their wiring probability is fixed and does not affect the placement of other labels. Those other labels are still uniform with at most $O(b)$ changes in the margins per fibre. The two assignments on its unprescribed points are independent. Status restrictions are a finite mixture of these full-label prescriptions.

Contract the selected paths. The number $s$ of paths lies between $N-b$ and $N$. Their start and end counts for arc $e$ equal $a_e$ minus the number of its prescribed selected arcs, so the counts are balanced. Before contraction the mean absolute entry deviations from $P$ are $O_b(n^{-1/2})$ by the same intersection estimate as for \eqref{jx}, with at most $O(b)$ fixed points and count changes. The contraction removes or changes at most $2b$ path records. Each entry therefore changes by $O_b(n^{-1})$ after normalization. All remaining selected matches are independent and uniform in the residual pools. Lemma~\ref{tour} and the polynomial bound on $d$ give conditional success $(1+O_b(n^{-1/2}))/N$, uniformly over possible prescriptions. Dividing by \eqref{jx} changes the one-cover factors by $1+O_b(n^{-1/2})$. Hence the shift for each directed cycle comes from removing the all-selected contribution $c^\ell$, while the alternating factors remain unchanged. The factors multiply for disjoint lists.

For an intersecting prescription of $E$ distinct arcs at $V$ points, condition on the marked assignments. All status pools have linear size, giving wiring probability $O(n^{-E})$ uniformly in those assignments, or zero if incompatible. After exposure, a selected cycle prevents success. Otherwise contract the selected paths. At least $N-E$ paths remain, and the tour bound gives success probability at most $m/(N-E)$. Dividing by \eqref{jx} preserves the bound $O(n^{-E})$ under Hamilton-cycle weighting. There are $O(n^V)$ point choices for each pattern and $E\ge V+1$ for distinct intersecting cycles. This proves that their contributions vanish.

Consequently all joint factorial moments converge to those of the indicated Poisson vectors under both laws. First moments give tightness. Higher moments give uniform integrability of each fixed moment. The independent Poisson vector has finite exponential moments and is determined by its moments.

\paragraph{Conditioning.}
The rows of $B$ sum to 2 and its odd traces vanish by bipartiteness. The absolutely convergent series for $-\log(1-z)$ applied to the eigenvalues in \eqref{secondX} gives
\[
 \log\mathcal R=\sum_{\ell\ge1}\frac{3^{-\ell}}{\ell}
 +\sum_{\ell\ge1}\frac{\tr(B^\ell)}{2\ell\,4^\ell}
 =\sum_j\lambda_j\delta_j^2,
\]
where $j$ lists the two families and lengths. Thus these families account for the full second-moment constant; no other cycle count is needed.

For completeness, put $V_n=X/\E X$. Let $Z_n$ be the count vector for a finite initial list, and $Z$ its original-limit Poisson vector. The likelihood ratio of the weighted limit to the original limit is
\[
 W(Z)=\prod_{j\text{ in list}}(1+\delta_j)^{Z_j}\exp(-\lambda_j\delta_j)>0.
\]
It satisfies $\E W^2=\exp(\sum_{\rm list}\lambda_j\delta_j^2)$ and $\E W^{-1}\le\mathcal R^{3/2}$. The latter follows from the Poisson formula $\E W^{-1}=\exp(\sum_{\rm list}\lambda_j\delta_j^2/(1+\delta_j))$ and $1+\delta_j\ge2/3$. For bounded $g$, convergence on the countable space under both laws gives
\[
 \lim_{n\to\infty}\E(V_n-g(Z_n))^2=\mathcal R-\E W^2+\E(W-g(Z))^2.
\]
Take $g=\min(W,M)$ for $M>1$. If $V_n=0$, either $g(Z_n)\le\eta$ or the squared error exceeds $\eta^2$. For $0<\eta<1$, the limiting probability of the first event is at most $\eta\mathcal R^{3/2}$ by the inverse moment bound. Therefore
\[
 \limsup_{n\to\infty}\Prb(X=0)
 \le\eta\mathcal R^{3/2}+\eta^{-2}
 \bigl(\mathcal R-\E W^2+\E(W-g(Z))^2\bigr).
\]
Let $M\to\infty$, increase the list to exhaust both families, and then let $\eta\downarrow0$. The bound vanishes. This proves Theorem~\ref{directed-three}.

\section*{Reproducibility}
The companion archive \texttt{replay.tar.gz} contains the replay script, a checksum, and instructions. Run \texttt{check\_linial\_lifts.py} with Python 3.10 or later. The script uses only the standard library. It checks the cycle-hit identity, the coloring criterion, and the rational integrals. It also tests the tour count and the directed moment identities on small instances.

The table gives finite checks of \eqref{sandwich} and \eqref{sandwich-simple}, with $h=1$ for order 12 and $h=3$ otherwise. Normalize the five ordinary path edges and the forced paths, except for one edge of each bypass. These edges form a forest. Six independent maps remain for order 12 and twelve for orders 18 and 22. The script searches the full undirected lift directly. It compares that answer to directed completion over distinct passing routes. These finite checks do not prove the limit.
\[
\begin{array}{rrrccc}
\toprule
 |V(G)|&n&\text{Lifts}&q_nu_{h,n}&\Prb(\text{Hamiltonian})&q_n\\
\midrule
12&2&64&7/64&7/64&1/8\\
12&3&46\,656&1027/5832&83/432&13/54\\
18,22&2&4096\text{ each}&59/512&59/512&1/8\\
\bottomrule
\end{array}
\]

\section*{Research system disclosure}
Nth Research Collective operates the research system Beyond. Beyond provided material assistance with the construction, proof, replay code, and manuscript. The author takes responsibility for the work.

\end{document}